\documentclass[11pt]{article}
\usepackage[letterpaper,left=1.05in,right=1.05in,top=1in,bottom=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,fancyhdr}

\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\newtheorem{thm}{Theorem}[section]

\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\setdifference}{\mathbin{\text{\textbackslash}}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathcal E}
\newcommand{\HH}{\widetilde H}
\newcommand{\D}{\Delta}
\newcommand{\m}{\mathfrak m}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\htq}{\operatorname{ht}}
\title{\vspace{-1.7em}\bfseries A counterexample to Katth\"an's third-strand conjecture\\[4pt]
\large Sharp rational coefficient heights and extremal ideal powers}
\author{}
\date{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\maketitle
\enlargethispage{0.25\baselineskip}
\begin{abstract}
An edge ideal on 220 vertices has a third linear strand that admits no
$0,\pm1$ matrices in any homogeneous bases over a field of characteristic
zero or at least five. This answers Conjecture 1 of Katth\"an (2019) negatively.
Five coefficient matrices have rank one with distinct image lines in a common plane.
Over $\Q$, for every fixed $d\ge3$ the worst minimum logarithmic height in the
$d$-linear strand of squarefree monomial ideals on at most $n$ variables
has order $n^{d-1}$.
We also realize the entire minimal resolution of any graph ring as a relabelled
interval subquotient of every minimal multigraded resolution of $\E_q^6$.
Consequences include exponential characteristic gaps in the sharp total Betti
bounds and failure of minimal regular cellular support over every field for
all sufficiently large $q$.
\end{abstract}

\section{Conventions and the coefficient question}
Let $S=k[x_1,\ldots,x_n]$ with its usual grading and also its fine grading.
The $d$-linear strand of a minimal resolution of an \emph{ideal} $I$ uses
the summands $S(-i-d)$ at homological index $i$, starting with generators
at index zero. We keep the variables fixed throughout. In particular our
basis obstruction allows arbitrary changes of basis in each total-degree
space, including mixing of different fine degrees.
A coefficient means the scalar multiplying one variable in one linear
entry. Write $\D_U$ for the induced subcomplex on $U$.
For a graph $G$, $I(G)$ is its squarefree quadratic edge ideal and
$S/I(G)=k[\Ind G]$.

Katth\"an \cite[Corollary 1 and Section 4.3, Conjecture 1]{K} gives a
signed basis in the second strand and asks for one in the third.
His discussion places the earlier Reiner--Welker obstruction \cite{RW}
in the fourth strand. The distinction between a resolution of $I$ and
one of $S/I$ shifts the index by one.

\begin{thm}\label{t:lines}
There is a simple graph on 220 vertices such that over any field of
characteristic zero or at least five, the map from index $213$ to
$212$ of the third linear strand of its edge ideal cannot have all
coefficients in $\{0,1,-1\}$ in any homogeneous bases.
\end{thm}

For rational numbers write $\htq(u/v)=\max(|u|,v)$ in lowest terms
with $v>0$, including $\htq(0)=1$. For $d\ge3$ define $H_d(n)$ as the maximum, over
proper squarefree monomial ideals over $\Q$ on at most $n$ variables,
of the minimum possible maximum height among the $d$-strand
coefficients in homogeneous bases. Use 1 for an empty strand.

\begin{thm}\label{t:height}
For every fixed $d\ge3$, as $n$ tends to infinity,
\[ \log H_d(n)=\Theta_d(n^{d-1}). \]
Restricting to edge ideals still gives a lower bound of order $n$ for the logarithm.
\end{thm}

\section{How to force image lines}
We use the following form of Hochster's formula with its linear maps.
The formula with maps is Katth\"an's Theorem 1 \cite{K}. Its hypotheses
here are a finite simplicial complex, a field and the minimal graded
resolution of its Stanley--Reisner ring over the vertex polynomial ring.
We give the argument to make the naturality in the basis obstruction explicit.

\begin{lem}\label{l:lin}
For $R=k[\D]$ the vector space at homological index $i$ after tensoring
a minimal free resolution with $k$ is the direct sum over $W$ of
$\HH^{|W|-i-1}(\D_W;k)$. The matrix of the variable $x_v$ in its linear
differential takes the $W$ summand to the $W\setdifference\{v\}$ summand by
signed restriction if $v\in W$, and is zero on it otherwise. For the ideal
$I_\D$ use index $i-1$ in place of $i$ for $i\ge1$.
\end{lem}
\begin{proof}
Compute $\Tor^S_i(R,k)$ by the Koszul complex on the variables tensored
with $R$. In degree $W$ a basis element is $x^{W\setdifference F}e_F$ with
$W\setdifference F$ a face, $|F|=i$. Complementing $F$ gives the augmented
cochain complex of $\D_W$. With positions in $W$ starting at zero, multiply
by $(-1)^{\sum_{u\in F}\operatorname{pos}_W(u)}$ to match incidence signs.
In nonsquarefree degrees, choose an index of exponent at least two.
Inserting its exterior generator and dividing the monomial by that
variable when the generator is absent gives a contracting homotopy
with the usual exterior sign. The monomial support is unchanged.

The linear differential is the connecting map for
$0\to\m/\m^2\to S/\m^2\to k\to0$ in the second Tor argument.
Indeed, on a minimal resolution of $R$ the connecting map keeps exactly
the entries modulo $\m^2$. To compute the same map on the Koszul side,
resolve these three modules $M$ simultaneously by
$S\otimes_k\bigwedge k^n\otimes_k M$ with differential contracting by
$x_j\otimes1-1\otimes x_j$. This resolves $M$: it is the Koszul
resolution of the diagonal tensored on the right with $M$ (the augmented
diagonal resolution splits as a complex of right modules, since its
terms and target are free there). These complexes are exact as a sequence
in $M$, degree by degree even after tensoring on the left with $R$.
Lifting coefficients from $k$ to constants modulo $\m^2$ shows that
the $x_v$ component of the connecting map is minus contraction by $e_v^*$.
On complementing exterior sets this is precisely restriction, up to a
sign depending on $i,W,v$ only. Finally truncate the ring resolution
to obtain the ideal resolution.
\end{proof}

\begin{lem}\label{l:plane}
Let $X$ be a finite connected complex with $H_1(X;k)=k^2$ and let
$Z_1,\ldots,Z_m$ be circle subcomplexes whose homology classes span
pairwise distinct lines, $m\ge2$. There is a complex on $N+m$ vertices,
$N=m|V(X)|$, for which the coefficient matrices of $m$ variables from
index $N-2$ to $N-3$ of the ideal's third strand have rank one.
Their image lines in a common plane are projectively the annihilators of
the given classes. If $X$ is flag and the circles are induced, the ideal
is an edge ideal.
\end{lem}
\begin{proof}
Replace each vertex of $X$ by $m$ copies. A set of copies is a face
when its projection is one. Write $U$ for all copies. Add one vertex
$v_j$ coning off the expansion of $Z_j$, and allow no face containing
two new vertices. In the flag case this is the clique complex of its
graph by the induced-circle hypothesis, so its ideal is generated by the
nonedges.

Every set of $N+1$ vertices contains $s\ge1$ apices and misses only
$s-1<m$ copies. It therefore projects onto $X$ with just those $s$ cones
added. This is a homotopy equivalence: choose one surviving copy per
vertex. Projection followed by the section is contiguous to the identity
because the union of each face with its image is a face. This projection
also respects the inclusion of $U$ when $s=1$.

The relative homology sequence for the cones gives the quotient of
first homology by the span of their attaching classes.
Thus $H^1$ vanishes for $s\ge2$. For $s=1$ the induced set is
$U\cup\{v_j\}$, with one-dimensional $H^1$ mapping into $H^1(X;k)$
as the specified annihilator. By Lemma~\ref{l:lin} these are all the
source summands for this strand and degree. Only the summand for $j$
can contribute to the coefficient of $x_{v_j}$.

Under any homogeneous basis changes the linear matrix transforms by
the constant change-of-basis matrices on source and target, since all
differentials vanish modulo $\m$. In particular the same target
isomorphism acts on every image line. This proves the assertion even
under total-degree mixing.
\end{proof}

\paragraph{A simplicial cylinder.}
Given a cyclically nonbacktracking closed walk
$p_0,\ldots,p_{\ell-1},p_0$ of length at least four in a graph, add
a new top cycle $y_0,\ldots,y_{\ell-1}$ and the triangles
\[
 \{y_i,y_{i+1},p_{i+1}\},\qquad
 \{y_i,p_i,p_{i+1}\} \qquad (i\bmod\ell).
\]
Use disjoint tops for different walks. This strip retracts onto the old
graph: collapse along the top edges, then along the diagonals $y_ip_{i+1}$,
then collapse the pendant edges. The oriented sum of the triangles
identifies the top cycle with the walk in homology.
When the bottom graph is triangle-free this construction is flag.
Indeed $y_i$ sees just $p_i,p_{i+1}$ below and consecutive tops have
just $p_{i+1}$ as common bottom neighbor, by nonbacktracking. Each top
is induced. A cone on any of these tops also preserves flagness.

\begin{proof}[Proof of Theorem~\ref{t:lines}]
Start with the wedge of two oriented squares $a,b$. Use the five strips
with bottom words $a,b,ab,ab^{-1},abb$. There are
$7+4+4+8+8+12=43$ vertices in $X$. The top classes are
\[
 (1,0),\quad (0,1),\quad (1,1),\quad (1,-1),\quad (1,2).
\]
Their pairwise determinants are nonzero in the stated characteristics.
Apply Lemma~\ref{l:plane} with $m=5$, hence $N=215$. Take the graph
of nonedges of the resulting complex.

In any proposed bases choose two target coordinate functionals independent
on the common plane. Projection to them is an isomorphism on the plane.
A nonzero column from each of the five coefficient matrices would now give
five distinct lines represented by nonzero vectors of $\{0,1,-1\}^2$.
There are only the two axes and the two diagonals.
\end{proof}

In characteristics two and three a monomial ideal defined by its monomials
always admits such coefficients over the prime field, by forming a minimal
resolution there and extending scalars. Hence the characteristic range for
the existence of counterexamples is exact. More generally over $\Q$,
any finite collection of distinct rational directions in the plane can
be used: take primitive representatives $(u,v)$ and walks $a^ub^v$.
The annihilator operation is projective in dimension two.
If the entries use at most $s$ scalar values including zero, the same
projection bounds the number of directions by $s^2-1$.

\section{Sharp height bounds}
\subsection{Four lines and a large invariant}
For $L\ge1$ we construct a bounded-degree flag complex with $O(L)$
vertices, first homology freely generated by $a,b$, and four induced
circles representing
\begin{equation}\label{eq:four}
 a,\quad b,\quad a+b,\quad a+2^L b.
\end{equation}
At each index $i=0,\ldots,L$ take a wedge of squares $a_i,b_i$
with common vertex $o_i$ and join successive $o_i$ by one edge.
For each $i<L$ impose the relations
\[
 a_{i+1}-a_i=0,\qquad b_{i+1}-2b_i=0
\]
by the preceding strips with cones on their tops. For instance go around
$b_{i+1}$, traverse the joining edge backwards, go twice around $b_i$
backwards and return on the joining edge. The other walk uses just one
backward lap. These are cyclically nonbacktracking. Add four further
strips, without cones, for $a_0,b_0,a_0b_0,a_Lb_L$. All lengths and all
vertex degrees are bounded independently of $L$. Collapsing the strips
before taking the quotients on $H_1$ gives the stated presentation:
attaching the cones divides first homology by precisely the subgroup of
the relations. The four tops have classes \eqref{eq:four}.

For the four lines of Lemma~\ref{l:plane}, take projected nonzero columns
$c_i$, and put $[ij]=\det(c_i,c_j)$. The invariant
\[
 \left|\frac{[14][23]}{[13][24]}\right|=2^L
\]
is unaffected by rescaling the columns, dualizing by the planar
annihilator, or by the target projection. If the scalar heights are
at most $H$, each determinant is a fraction with numerator bounded by
$2H^4$ in absolute value and denominator at most $H^4$. Consequently
$2^L\le 4H^{16}$. This proves the flag lower bound.

\subsection{Higher-dimensional telescopes}
For every fixed $h\ge1$, the plane lemma works with $h$-spheres in
place of circles. Use $H_h(X;k)=k^2$ and the strand $d=h+2$.
Indeed attaching cones on the spheres quotients $H_h$ by their classes
because $\HH_{h-1}(S^h)=0$. The expansion and deletion argument is
unchanged. The two ideal indices are $N+1-d$ and $N-d$ by
Lemma~\ref{l:lin}. We now give the bounded-degree input in all dimensions.

Take $L+1$ copies of a wedge of two triangulated $h$-spheres with classes
$a_i,b_i$. Connect successive wedge points by an edge. First homology
in the preceding construction is replaced by homology in degree $h$:
the union of the connecting edges is a tree, so the indicated classes
are a basis. For each consecutive pair use maps from triangulated
$h$-spheres representing $a_{i+1}-a_i$ and $b_{i+1}-2b_i$ in that
pair with its connecting edge. Use four more maps for the classes
$a_0,b_0,a_0+b_0,a_L+b_L$. Each map is local to at most two consecutive
wedges and has bounded size depending only on $h$. To see existence,
pinch disjoint balls of the domain to copies of spheres by collapsing
their boundaries, map the spheres with the required orientations, and
use collars to run from a common base point along connecting paths.
A simplicial representative exists after subdividing the domain:
the inverse images of the open vertex stars cover the sphere. Subdivide
until each closed star fits in one such inverse image, using compactness
and the geometric mesh reduction under barycentric subdivision.
Choose that target vertex. On each simplex the chosen vertices lie in
the carrier of the original image of any interior point, giving a
simplicial map homotopic to the old one by straight segments. Only
finitely many templates are needed.

For precision, realize all mapping cylinders as follows. Take the
poset of nonempty faces of the bottom complex, and one separate
poset of nonempty faces for each domain. Declare a bottom face
$\tau$ below a domain face $\sigma$ precisely if $\tau\subseteq f(\sigma)$,
with $f$ the associated simplicial map. No different domain copies
are comparable. Take the complex of chains. It retracts up to homotopy
to the subdivided bottom by sending $\sigma$ to $f(\sigma)$ and fixing
the bottom. This order map is pointwise below the identity. The
homotopy is given on each chain by the usual prism triangulation,
using the images of an initial segment under the retraction and the
remaining vertices under the identity, with the transition vertex
used on both levels. Thus each domain copy has the specified homology
class. A mixed chain starting its domain part at a face of size $s$
has at most $s$ bottom and $h+2-s$ domain terms.
The complex is flag, as are the cones we now attach on the induced
domain copies of the relation maps, one apex per relation. The
remaining four domain copies are induced spheres. The relative
sequence of the attached cones gives the desired free rank-two
group and \eqref{eq:four}. The map induced on the subdivided domain agrees up to homotopy with the original map, since both images of a chain lie in the image simplex of its largest face. The combined complex has dimension at most $h+1$,
$O_h(L)$ vertices, and bounded graph degree since all incident
templates are local and of bounded size.

The same determinant estimate therefore gives $\log H_d(n)=\Omega_d(n)$
even when the maximum is restricted to edge ideals in every fixed strand $d\ge3$. We next compress while
retaining the actual homology classes.

\subsection{Compression with the four classes preserved}
The coloring step is related to Newman's pattern complexes
\cite[Lemmas 2--3]{N}. Here the free part and the marked classes must
survive. We give the full argument over $\Q$.

\begin{lem}\label{l:compress}
Fix $h\ge1$. Let $X$ have dimension at most $h+1$, $M$ vertices and
bounded graph degree. Mark a bounded number of vertices.
There is a complex $Z$ on $O(M^{1/(h+1)})$ vertices with an isomorphism
on rational $H_h$ induced by a simplicial map from $X$. The map embeds
each marked subcomplex (all its vertices marked) as a subcomplex.
Constants may depend on $h$ and the two bounds.
\end{lem}
\begin{proof}
Color vertices first with a bounded number of colors so that vertices
at distance at most two have different colors. Greedy coloring of the
square graph suffices. Two intersecting, distinct $h$-faces already have
different color sets. Refine by independent uniform colors in
$[s]$, where $s=\lceil C M^{1/(h+1)}\rceil$.
For each pair of disjoint $h$-faces the probability of equal refined
color sets is at most $(h+1)!/s^{h+1}$. Each collision event shares
variables with at most $D=O(M)$ other events, because each vertex belongs
to boundedly many faces and there are $O(M)$ faces. For $C$ large
the probability is at most $1/(4(D+1))$.

For completeness, write $z=1/(2(D+1))$. The conditional probability
of any event given avoidance of any set of other events is at most $z$.
Induct on the conditioning size, conditioning on the nonneighbors
first (which preserves the unconditional probability) and dividing by
the conditional probability of avoiding the at most $D$ neighbors.
The latter is at least $(1-z)^D\ge1/2$ by the shorter conditioning
bounds. With no neighbors independence suffices. The same induction
gives positivity of all avoidance probabilities by the chain rule.
So an injective coloring on $h$-faces exists. Give every marked vertex
a fresh color, which preserves the property.

Let $Y$ consist of the color images of all faces. Distinct
$(h+1)$-faces remain distinct as their $h$-faces are distinguished.
Choose a subcomplex $T$ containing the entire $(h-1)$-skeleton and
just those $h$-faces whose boundaries form a column basis of
$\partial_h$ over $\Q$. Let $P$ be the image subcomplex of $T$ in $Y$.
The relative chain complexes of $(X,T)$ and $(Y,P)$ are isomorphic:
the lower chain groups vanish and the remaining faces match bijectively.
We have $H_h(T)=0$ and $H_{h-1}(T)\to H_{h-1}(X)$ injective since
the boundary spans agree. Adjoin a new cone on $P$ to obtain $Z$.
The pair sequences and the relative chain identifications give
\[
 H_h(X)\simeq H_h(X,T)\simeq H_h(Y,P)
 \simeq H_h(Z,\operatorname{cone}P)\simeq H_h(Z),
\]
with reduced groups at degree zero when needed. These are the maps of the
construction. Unique colors preserve the marked subcomplexes.
\end{proof}

Mark the vertices of the four test spheres, whose number is bounded.
Apply the lemma and then the expansion with four copies. The spheres
need only be subcomplexes here. Taking $L$ a sufficiently small fixed
multiple of $n^{h+1}$ rounded down proves
$\log H_d(n)=\Omega_d(n^{d-1})$. The compressed example may cease to
be flag.

\subsection{Uniform upper bound}
On each induced subcomplex write the cocycles in degree $h$ in
oriented face coordinates. Let $e$ be the number of $h$-faces, at most
$\binom n{h+1}$. Choose independent columns of the coboundary matrix
$\delta^{h-1}$ and pivot rows for these columns. Every cohomology
class has exactly one cocycle vanishing in those rows, by subtracting
a unique linear combination of the chosen columns.
Use the equations $\delta^h z=0$ together with these vanishing rows.
Take a maximal independent set of equations and a nonsingular pivot
minor. Set the free coordinates successively to standard basis vectors.
Each row has at most $h+2$ nonzero entries, all signed units. Cramer's
rule and the row norm determinant bound give numerators and a common
positive denominator bounded by $(h+2)^{e/2}$, also for the empty minor.

After restricting a basis vector to a smaller induced subcomplex, subtract
the coboundary there determined by the new pivot rows. This second
system has rows of at most $h+1$ signed units. All minors, including
cofactors, are at most $(h+1)^{e/2}$ in absolute value. By the adjugate
formula the new coordinates have a common denominator dividing the
product of the old denominator and the absolute pivot determinant,
and absolute numerators at most
$(1+(h+1)e)(h+2)^{e/2}(h+1)^{e/2}$ with this denominator.
Read off the new free coordinates to get the restriction matrix.
Lemma~\ref{l:lin} applies simultaneously to all these bases, which
lift by constant changes in each fine shift. This proves the matching
upper bound $\log H_d(n)=O_d(n^{d-1})$ and Theorem~\ref{t:height}.

\section{Every graph resolution inside a fixed power}
Let $P_q=k[Y_W:\varnothing\ne W\subseteq[q]]$ and
\[
 \epsilon_i=\prod_{W\ni i}Y_W,\qquad
 \E_q=(\epsilon_1,\ldots,\epsilon_q).
\]
The minimal generators of $\E_q^r$ are the monomials
$\epsilon^z=\prod_i\epsilon_i^{z_i}$ for nonnegative integer vectors
of sum $r$. The $Y_W$ exponent is $z(W)=\sum_{j\in W}z_j$.
Singletons separate all vectors, none of which dominates another.
The lcm lattice consists of the lcms of subsets of these generators
ordered by divisibility, with the empty lcm equal to 1.

\begin{thm}\label{t:interval}
For every finite simple graph $G=(V,E)$ with $m=|E|\ge1$ and
\[
 q\ge 2+|V|+2m,\qquad r\ge6,
\]
there are labels $a\mid M$ in the lcm lattice of $\E_q^r$ such that
$[a,M]$ is isomorphic to the lcm lattice of $I(G)$, including its bottom.
From any based minimal finely graded resolution of the \emph{ideal}
$\E_q^r$ one obtains a minimal resolution of the \emph{ring}
$k[x_v:v\in V]/I(G)$ as follows.
Keep the interval subquotient, subtract $3m-1$ from homological degrees,
and replace each monomial ratio by the ratio of the corresponding graph
labels, preserving its scalar coefficient. A degreewise sign change is
harmless. The construction works over every field with the same labels.
\end{thm}

We first prove the assertion on labels for equality in both parameter
bounds. Name the $q$ coordinates $b_1,b_2$, $x_v$ for vertices and
$t_i,s_i$ for edges. Here the symbols denote unit vectors or coordinate
names in a test, not the polynomial variables $Y_W$. For $i=\{u,v\}$
put $X_i=x_u+x_v$ and use four vectors of weight six:
\begin{equation}\label{eq:atoms}
\begin{aligned}
 C_i&=b_1+b_2+t_i+s_i+X_i, & B_i&=t_i+s_i+2X_i,\\
 D_i&=b_1+2t_i+s_i+X_i, & F_i&=b_2+t_i+2s_i+X_i .
\end{aligned}
\end{equation}
Identify these vectors with their monomials. Let $A$ be all $B_i,D_i,F_i$,
called the anchors, $a=\lcm A$, and $M$ the lcm of all $4m$ monomials.

\begin{lem}\label{l:div}
The only minimal generators dividing $M$ are the displayed $4m$ generators.
\end{lem}
\begin{proof}
Let $z$ be such a divisor. Every sum on a subset of coordinates is at
most its maximum on the displayed vectors and at least its minimum, by
complementation and the fixed sum six. In inequalities write coordinate
names for their values on $z$, and $T=\sum_i t_i$, $S'=\sum_i s_i$,
$X=\sum_v x_v$. All tests below have coefficients zero or one. Their bounds can be
checked directly on the four rows of \eqref{eq:atoms}.
Testing $\supp z$ gives score six, so the support contains the whole
support of one displayed vector. In particular there is an edge
$i=\{u,v\}$ with $t_i,s_i,x_u,x_v$ all positive.

First suppose $b_1>0$. Then $b_1=1$. The tests $b_1+S'\le2$,
$b_1+x_w\le2$ for every $w$, and
\[
 s_i+b_1+x_w\le2\quad (w\notin i)
\]
give $S'=1$ and exactly $x_u=x_v=1$ on the vertex side.
If $b_2=1$ we obtain $C_i$. Otherwise $T=2$. A second tag at
$j\ne i$ is impossible: choose $u\in i\setdifference j$ and test
\[
 t_j+s_i+b_1+x_u\le3 .
\]
Indeed on edge $i$ the $t_j$ term is absent, on $j$ both $s_i$ and
$x_u$ are absent, and on every other edge both tags are absent.
This yields $D_i$. Exchanging $(b_1,t)$ with $(b_2,s)$ covers $b_2>0$.

Now $b_1=b_2=0$. Since $2\le T+S'\le3$ we have $X=4$ or $3$.
For either endpoint $u$ of $i$ the test
\begin{equation}\label{eq:omit}
 t_i+s_i+\sum_{w\ne u}x_w\le4
\end{equation}
holds: on $i$ at least one endpoint contribution is removed, and
other edges have no indicated tags. If $X=4$, both endpoints have
weight at least two and this is $B_i$. If $X=3$, the additional tag
cannot be on $i$ by \eqref{eq:omit} applied at both endpoints.
By symmetry the tags are $t_i,s_i,t_j$ for $j\ne i$. The tests
$t_i+s_i+t_j+x_w\le4$ force three distinct vertices $u,v,w$.
Choose the endpoint $u$ of $i$ so that $\{u,w\}\ne j$. Then
\[
 t_i+s_i+t_j+x_u+x_w\le4.
\]
On $i$ only one of the two vertices contributes, and the same is true
on $j$ if it meets the pair. Elsewhere the vertex sum is at most four
and there are no tags. But $z$ gives five, a contradiction.
\end{proof}

\begin{lem}\label{l:order}
Every subfamily with lcm divisible by $a$ and dividing $M$ contains $A$.
For $J\subseteq E$ put $U(J)=\bigcup_{i\in J}i$ and
$M_J=\lcm(A\cup\{C_i:i\in J\})$. Then
\[
 M_J\mid M_{J'}\quad\Longleftrightarrow\quad U(J)\subseteq U(J').
\]
\end{lem}
\begin{proof}
The singleton tests $t_i,s_i$ uniquely maximize at $D_i,F_i$.
The test $\{x_u,x_v\}$ uniquely maximizes at $B_i$ since the graph
is simple. This forces all anchors by Lemma~\ref{l:div}.

Consider any coordinate test $W$ for which some $C_i$ strictly beats
all anchors. Comparing with $D_i,F_i$ forces both $b$ coordinates present
and both tags of $i$ absent. Comparing with $B_i$ then forces at most
one endpoint selected. Thus this score is at most three. Any tag anywhere
would give an anchor score at least three, so no tags are selected.
The selected vertices form an independent set $P$ since an edge inside
it would give an anchor score four. If $P$ meets an edge, the anchor
maximum is two and the new maximum is three precisely when $U(J)$ meets
$P$. If $P$ meets no edge, the anchor maximum is one and the new maximum
is two precisely when $J$ is nonempty. All these tests are monotone in
$U(J)$. Conversely the test $\{b_1,b_2,x_v\}$ detects whether the
nonisolated vertex $v$ is covered. This proves the equivalence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:interval}]
We detail the effect on differentials, since equality of Betti numbers
alone would not imply the assertion. A fine homogeneous matrix entry
from label $d$ to label $e$ vanishes unless $e\mid d$, and otherwise
is a scalar times $d/e$. Keep the subcomplex on labels dividing $M$
and quotient by the subcomplex whose labels there are not multiples
of $a$. Both operations preserve homogeneous maps and homotopies.
Relabel the result by Lemma~\ref{l:order}, replacing $M_J$ by
$\prod_{v\in U(J)}x_v$. The order isomorphism and telescoping of ratios
along chains preserve all matrix identities, including homotopies.

To see this on a resolution, take the Taylor resolution of the ideal.
It uses nonempty subsets of generators in degree one less than their size,
with lcm labels and signed deletion maps weighted by label ratios.
It is a resolution because every monomial strand, augmented by the
ideal, is the augmented simplex on the generators dividing the monomial,
or zero. Every label of a minimal resolution occurs in this one: tensoring
both resolutions with the residue field computes the same graded Tor
and the minimal differential then vanishes. The two free resolutions are
homotopy equivalent by degree-preserving maps. Indeed lift the identity
on the resolved ideal successively on each homogeneous generator using
exactness, and lift the differences of the composites from the identities
in the same way to get the homotopies.

On the Taylor resolution the retained basis consists precisely of $A$
together with arbitrary subsets of the $C_i$, including the empty subset
of these. Order the anchors first. Deleting one of them vanishes in the
quotient. After the indicated shift and relabelling the remaining complex
is the Taylor resolution of the graph ring, including its degree-zero
copy of the ring of variables, up to a uniform differential sign
$(-1)^{3m}$. This proves exactness in positive degrees and gives the
claimed zeroth homology for the relabelled minimal resolution. Minimality
survives because distinct comparable labels remain distinct. Terms below
the shifted zero degree vanish, as is also clear from the Taylor labels.

Extra coordinates are set to zero throughout and the singleton tests
exclude them from any divisor. For $r>6$ add the same nonnegative vector
of weight $r-6$ to every displayed vector. Complementary tests force
every divisor of the new top to dominate this translation coordinatewise.
Subtracting it recovers precisely the old inequalities, and the order
of lcms of nonempty families is unchanged.
\end{proof}

\section{Consequences for the extremal family}
Write $M(U)$ for $M_J$ when $U=U(J)$. For a nonempty union of edges,
Theorem~\ref{t:interval} and Lemma~\ref{l:lin} give, for ideal Betti numbers,
\begin{equation}\label{eq:formula}
 \beta_{3m+|U|-j-2,M(U)}(\E_q^r;k)
 =\dim_k\HH^j(\Ind(G[U]);k).
\end{equation}
This single interval works for all such $U$ and all fields simultaneously.

\begin{cor}\label{c:all}
For every finite simplicial complex $K$ with at least one vertex
and not a full simplex, let $G$ have the nonempty faces as vertices
and the incomparable pairs as edges. For every $r\ge6$ and all
$q\ge 2+|V(G)|+2|E(G)|$, \eqref{eq:formula} at $U=V(G)$ gives the
entire reduced cohomology dimension sequence of $K$, in reverse order.
The integral Taylor strand after killing all variables has homology
given by the same formula with integral reduced cohomology groups.
\end{cor}
\begin{proof}
Every face misses some vertex, hence is incomparable with its singleton.
The independence complex is the barycentric subdivision, since a pairwise
comparable family is a chain. Its realization subdivides each simplex by
the barycenters of nested faces.

For the integral statement use the Taylor comparison on the interval
itself, before passing to a minimal resolution. Killing all variables
keeps precisely equal-label deletions and the strand at $M$ becomes,
with the same shift, the full-vertex strand of the Taylor resolution
of $\Z[x_v]/I(G)$ after setting the variables to zero.
Both Taylor and Koszul arguments above work over $\Z$ here: one resolves
the graph ring by free polynomial modules and the other resolves
$\Z$ by the variables. Taking the total complex of their tensor product
and using either augmentation computes the same Tor groups,
degree by degree. The complement identification of the Koszul strand
uses only signs, so the result is integral cohomology.
\end{proof}

\begin{cor}\label{c:gap}
For every prime $p$ and every $r\ge6$, for all sufficiently large $q$
there is an index $i$ such that
\[
 \beta_i(\E_q^r;\mathbb F_p)-\beta_i(\E_q^r;\Q)
 \ \ge\ \exp(c_p q)
\]
for some $c_p>0$. A single multidegree already gives this lower bound.
\end{cor}
\begin{proof}
Make a finite complex $K_p$ from a square by the strip on the $p$-fold
walk around it and a cone on the top. The relative sequence for the
cone gives the two-term reduced homology calculation
$\Z\xrightarrow{p}\Z$ in degrees two and one, since the strip retracts
onto the square. Hence over $\mathbb F_p$ reduced cohomology has
dimension one in each of degrees one and two, and over any field of
other characteristic it vanishes. This complex is flag by the strip
description. Its graph of nonedges has no isolated vertices: an isolated
vertex would make the complex a cone, contradicting that computation.

Take $l$ disjoint copies of this graph. The independence complex is the
join of $l$ copies of $K_p$. Its reduced cochain polynomial over
$\mathbb F_p$, counting cohomology dimensions, is
$t^{l-1}(t+t^2)^l$. Indeed augmented chains of a join are the tensor
product of augmented chains shifted by one, by writing each face as
a union in the two factors. Over a field split each complex into homology
and contractible pairs. The join is rationally acyclic.
Now take $l=\lfloor(q-2)/(|V(G_p)|+2|E(G_p)|)\rfloor$, where $G_p$
is one copy. The central coefficient is at least $2^l/(l+1)$.
Apply \eqref{eq:formula} with the full vertex set. At every other label
the dimension over $\mathbb F_p$ is at least the rational dimension,
since reducing the integral Taylor matrices can only lower ranks.
\end{proof}

These total Betti numbers are the sharp simultaneous upper bounds for
ordinary $r$th powers of ideals minimally generated by $q$ squarefree
monomials over the same field \cite[Theorem 3.8(4)]{E}.
Here is a direct justification. Map each $Y_W$ to the product of the
variables occurring in precisely the generators indexed by $W$, using
1 for an empty product. Supports of these images are disjoint. This
sends the labelled Taylor complex to the Taylor complex on the list of
products generating the desired power, possibly with redundancies.
For a minimal resolution replace the labels and ratios in the same way.
The comparison maps and homotopies still satisfy their identities,
so the result is a resolution with the original ranks. The extremal
ideal itself attains the bounds. Thus the characteristic dependence
applies to the maxima themselves.

\begin{cor}\label{c:cw}
For all $q\ge 2002$ and $r\ge6$, no minimal finely graded resolution
of $\E_q^r$ is supported on a labelled regular CW complex over any field.
\end{cor}
\begin{proof}
Here we need only fine bases. Use the 43-vertex complex in the proof
of Theorem~\ref{t:lines} and add the five apices directly, without making
copies. In each fine degree consisting of the base plus one apex, the
restriction to the base still exhibits the same five lines in the
two-dimensional target. With fine bases no other source degrees can
mix with them. The same projection argument therefore applies.
This 48-vertex flag complex has $116+36=152$ edges, since the core has
eight bottom edges and three per top vertex. Its nonedge graph has
$m=\binom{48}2-152=976$ edges, giving $2+48+2m=2002$.
A regular cellular differential has scalar entries $0,1,-1$ after
orienting the cells, since each codimension-one incident face has
incidence number $\pm1$. The interval construction preserves these
scalars up to signs. In characteristic zero this contradicts
the five-line obstruction after truncation to the edge ideal.

If such a minimal regular cellular resolution exists in positive
characteristic, take the same labelled oriented cells over $\Q$.
The cellular differential with monomial ratios squares to zero
integrally, and every augmented monomial strand exact modulo $p$ is
exact over $\Q$ by the rank comparison. The nonzero incidences remain
nonzero modulo $p$, so no equal-label incidence can appear over $\Q$.
Thus minimality is preserved, contradicting the characteristic-zero
case. This argument uses regularity and does not exclude arbitrary
nonregular CW support.
\end{proof}

\clearpage
\section{Scope and comparisons}
The coefficient obstruction concerns the third strand in the grading of
the ideal, with ordinary homogeneous bases and fixed variables. The
determinant argument bounds rational heights, including denominators.
It makes no assertion about magnitudes after arbitrary real rescaling.

Chau et al.\ \cite[Theorem 7.3]{C} prove that the third powers of
the extremal ideals are Scarf. Their arXiv v2 submission comments
already report a counterexample to their Conjecture 1.2.
The contribution in Section 4 is a uniform construction of graph
resolutions inside a single family of fixed powers. The regular cellular
conclusion uses the coefficient obstruction and goes beyond failure of the
Scarf complex. Characteristic dependence in powers of other monomial
ideals has a substantial history, including \cite{B}. The simultaneous
maxima and the single multidegree in Corollary~\ref{c:gap} are the
specific points here. We have not determined the smallest power with
such universality. Neither the smallest graph for Theorem~\ref{t:lines}
nor the optimal height order for flag complexes is claimed.

\paragraph{Verification notes.}
The proofs do not use an exhaustive search. The supplementary scripts
check the small incidence calculations and the five-circle complex
independently of the asymptotic arguments. The first script verifies all 32 apex subsets over each of three fields. The second checks generator divisors, forced anchors, and interval order for seven small graphs, up to the complete graph on four vertices.

\par\medskip\noindent AI tools used: ChatGPT
\end{document}